\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,lmodern,mathpazo}
\usepackage[scaled=.92]{helvet}
\usepackage{microtype,graphicx,booktabs,array,fancyhdr,titlesec}
\usepackage[table]{xcolor}
\usepackage[left=23mm,right=23mm,top=24mm,bottom=23mm,headheight=22pt,headsep=8mm]{geometry}
\usepackage[pdfencoding=auto,hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={The maximum number of halving lines on 28 points},
  pdfauthor={Jiang Sheng (human submitter)},
  pdfsubject={AI-assisted research preprint and Lean 4 formalization, version 1, 23 December 2026. No human peer review.},
  pdfcreator={LaTeX},pdfproducer={pdfTeX}}
\definecolor{navy}{HTML}{122E42}
\definecolor{teal}{HTML}{006866}
\definecolor{soft}{HTML}{EAF3F3}
\definecolor{slate}{HTML}{3F5662}
\definecolor{ruleline}{HTML}{BFCED3}
\definecolor{body}{HTML}{182A36}
\color{body}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleline}\leaders\hrule height .4pt\hfill}}
\titleformat{\section}{\Large\sffamily\bfseries\color{navy}}{\textcolor{teal}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{8pt}{6pt}
\titleformat{\subsection}{\large\sffamily\bfseries\color{teal}}{}{0em}{}
\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\newcommand{\lead}[1]{\textbf{\color{navy}#1}\enspace}
\newcommand{\name}[1]{\texttt{\small #1}}
\newcommand{\pos}[1]{\left(#1\right)_+}

\newcommand{\Guide}[1]{\par\vfill\noindent{\small\color{slate}\sffamily\textbf{Lean}\enspace #1}\par}
\newcommand{\newpart}{\clearpage}
\begin{document}

{\fontsize{23}{27}\selectfont\sffamily\bfseries\color{navy}
The maximum number of halving lines\\on 28 points\par}
\vspace{3pt}
{\sffamily\small\color{teal}Jiang Sheng (human submitter)\quad\textbullet\quad
AI-assisted research preprint\quad\textbullet\quad No human peer review\par}
\vspace{6pt}

\lead{Abstract.} We prove that 28 points in general position in the real plane determine
at most 63 halving lines, and give an integer configuration attaining this bound.
The upper bound holds for every reduced reversal on 28 labels. Deleting three labels
reduces a hypothetical counterexample to three arcs on 25 labels. Counting exchanges
near the middle leaves only two triples of group sizes. A finite check then excludes
every remaining possibility. The accompanying Lean formalization verifies the reduction
and the certificates for this last step.

\section{From lines to adjacent exchanges}

For a finite set $S\subset\mathbb R^2$ with $|S|=28$ and no three points collinear,
a \emph{halving line} has 13 points in each open half-plane. Exactly two points remain
on the line. Thus a count of distinct lines agrees with the count of unordered endpoint
pairs giving a $13$--$13$ split. Let $h(28)$ be the largest possible count.
Earlier work determined the exact values through
27 points \cite{abrego}. The alternatives 63 and 64 for 28 points were recorded
in 2008 \cite{oeis}.

\medskip
\noindent\begin{minipage}[t]{.588\linewidth}
\vspace{0pt}
\lead{An integer witness.} Let $R(x,y)=(-y,x-y)$ and take
\[
\begin{aligned}
B=\{&(-4,6),(-12,7),(-21,9),\\
    &(-34,12),(-38,13),(-31,11),\\
    &(-18,7),(-11,4),(-16,-65)\}.
\end{aligned}
\]
The set $\{(0,0)\}\cup B\cup R(B)\cup R^2(B)$ has 28 distinct points.
For each unordered pair $u,v$, count signs of the determinants
$\det(v-u,w-u)$ over the remaining points $w$. All $3\,276$ unordered
triples have nonzero determinant, with minimum absolute value one.
Exactly 63 of the 378 pairs have 13 positive and 13 negative signs.
\end{minipage}\hfill
\begin{minipage}[t]{.36\linewidth}
\vspace{0pt}\centering
\includegraphics[width=.94\linewidth]{witness.pdf}\\[-1pt]
{\footnotesize\sffamily\color{slate}The line $17x+12y+222=0$ separates 13 squares from 13 disks.}
\end{minipage}

\subsection{The upper bound as a problem about orders}
Order the points by a rotating linear functional, starting away from ties. Over a
half-turn each pair trades places once and the order reverses. At a tie there is no
third point of equal value. Parallel pairs that tie simultaneously are disjoint and
their adjacent exchanges commute. This is the allowable-sequence description of the
plane configuration \cite{goodman}. One may equally shear to distinct horizontal
coordinates and order the crossings by slope, breaking ties lexicographically.

Call the exchange of slots $r,r+1$ an exchange at \emph{gate} $r$. In the sweep,
the line through the exchanged pair has $r-1$ and $n-r-1$ points on its two sides.
A reduced reversal reverses the order by adjacent exchanges, meeting each pair once.
After omitting idle steps, it suffices to prove $H\le63$ for the number $H$ of gate 14
exchanges in \emph{every} reduced reversal on 28 labels.

{\small\color{slate}\lead{AI contributions.} The proof and Lean formalization were developed primarily using OpenAI Codex.
Claude and Gemini independently reviewed the computational proof. The human submitter cannot independently understand or check the complete proof and relies on these AI reviews and Lean kernel verification. No human peer review or provider endorsement is implied.\par}

\Guide{See \name{H28.halving\_lines\_28}, \name{Certificate}, \name{Lower}, \name{Projection}, \name{Geometry} and \name{Affine}.}

\newpart
\section{Three deletions and the four central gates}

\lead{Choosing three labels.} For $n\ge5$, let $L=\binom n2$ and $m=\lfloor n/2\rfloor$.
Append the mirror word, replacing gate $r$ by $n-r$, and repeat with period $2L$.
Orders $L$ steps apart are reverses. A label that visits the first slot is a
\emph{pole}. Starting there it reaches the last slot in $L$ steps and moves
exactly $n-1$ times, hence traverses each gate once in order. It then returns.

Mark a pole's change from the left side to the right. For odd $n$, assign a pole
in the central slot to its destination side. The reverse change occurs $L$ steps later.
Each mark has another mark strictly between it and its antipode. Indeed the pole in
slot one just before the marked step is different, cannot leave the left side in this
step, and must do so before the antipode. All successive gaps are therefore $<L$.
Choose three marks whose cyclic gaps are $\le L$. Given a mark, take the marks
bracketing its antipode, or, if the antipode is marked, take both and any third mark.

Immediately before each step, the selected poles on the left are exactly those marked
in the next $L$ steps including this step. Neither that interval nor its complement
can contain all three, by the gap bound. Thus one or two selected poles are on the left.
Split a simultaneous central exchange of two selected poles into two formal changes,
using the same label order at the antipode. Choose the order to keep the counts
alternating between one and two. The inserted intervals are empty.

\lead{Keeping three arcs.} Delete the three poles and all their exchanges.
Write $N=n-3$. The six changes cut the period into six arcs. Keep those with one
selected pole on the left. Number the cuts so the retained arcs run from $0$ to $1$,
$4$ to $5$, and $2$ to $3$, in that reading order. Each end is the reverse of the
next start, as the two cuts are antipodal. Each remaining pair meets once across
these arcs, since exactly one of its two antipodal meetings is retained.
Write $g_r$ for their combined gate counts. When $n$ is even, the original central
gate on the retained arcs corresponds to gate $m-1$ of the remaining labels.
Each deleted pole crosses the central gate once per half-period. Counting the distinct
meetings involving them gives $H=c+g_{m-1}$ with $c\le3$.

\subsection{The shallow recurrence}
The layer of gate $r$ is $\min(r,n-r)-1$. Let $S_k$ count exchanges of layer
at most $k$ in the original half-period and $q_k$ in the smaller word, taking negative
indices as zero. Every half-period of the restricted word has the same counts
$q_k$ as the three retained arcs, since reflection preserves layers. For $k\ge1$ and $2k+4\le n$,
\[
 S_k\ \ge\ 6k+3+q_{k-2}+g_k,\qquad g_k\ \ge\ 3k-N.                 \tag{1}
\]
Each pole contributes $2(k+1)$ shallow exchanges with at most three double counts
in all. From either end a remaining gate $r\le k-1$ has at most two poles before it,
as its original gate is at most $r+3\le m$. It is therefore shallow. On the retained
left side the original gate corresponding to $k$ is at most $k+3\le m+1$.
Only one pole can precede this exchange, so it too is shallow.
These contributions are disjoint as $N\ge2k+1$. The labels staying in the first $k$ slots throughout
an arc are disjoint across arcs by the reversed boundaries. Every other initial
occupant must exit, proving the second inequality.

Iteration at $(n,k)=(13,1),(16,3),(19,5),(22,7),(25,9)$ gives $9,30,63,110,172$
as successive bounds. For $n=28$ the remaining 25 labels satisfy $q_9\ge172$,
$g_{11}\ge8$ and $g_{11}+\cdots+g_{14}=300-q_9$. In one arc, consecutive gate 13
exchanges require gate 12 or 14 between them to avoid repeating a pair.
Thus $g_{12}+g_{14}\ge g_{13}-3$. If $H\ge64$, then $g_{13}\ge61$ and
$2g_{13}+g_{11}\le303-q_9\le131$, forcing
\[
 \boxed{\,g_{13}=61,\qquad g_{11}\le9,\qquad g_{12}+g_{13}+g_{14}\ge119.\,} \tag{2}
\]
\Guide{See \name{Marks}, \name{Trim}, \name{Deletion}, \name{Shallow} and \name{critical\_of\_large} in \name{Deep}.}

\newpart
\section{Residents, free labels and mixed exchanges}

Call a label a resident of an arc if it stays in the first 11 slots throughout that
arc, including both endpoints. Write $X_j$ for its resident group and $f_j=|X_j|$,
with $j$ taken cyclically modulo three. The groups are disjoint, and
$33-\sum_j f_j\le g_{11}\le9$. There are $m=25-\sum_j f_j\in\{0,1\}$ free labels.
Here and below $m$ denotes this new quantity.

\subsection{Making the residents a fixed initial segment}
For each arc record the gate 11 exits and entries. Omit the original exchanges below
gate 11. Within the first 11 slots maintain three successive lists. First come the
residents in their initial order, then the other initial occupants still awaiting
their first exit in decreasing order of first exit time, then all present entrants in
increasing order of most recent entry. A returning label belongs to the third list.

Sort initially into this order using adjacent exchanges of inverted pairs. At gate 11,
move the designated exiting label to slot 11 and perform the recorded exchange.
If the label was still in the second list it was last there. Otherwise it crosses
only later entrants. Delete it from its list and append the entrant to the third list.
This restores the invariant. External slots never change during the preparation,
so all larger gates can be executed verbatim. At the end sort to the required endpoint.

To see that no pair is repeated, consider any maximal interval during which two labels
are both inside. At an entry or exit the boundary label is rightmost. For two initial
occupants the one due to leave first is already placed farther right, or both are
residents and only the final sort can exchange them. If one entered later, they
cross exactly when the earlier occupant leaves before the later entrant, or in the
final sort if both stay and the endpoint requires it. In every case there is at most
one crossing, determined by the relative orders at the two boundaries. These orders
agree with the original word. Hence two distinct intervals cannot both force a crossing.

Move the initial sort across the preceding reversed boundary and the final sort across
the following one. This reflects every moved gate $r$ to $25-r\ge15$.
The two blocks transferred across the same boundary act at opposite ends and commute.
This fixes the residents on their arc, preserves every pair count and leaves gates
11 through 14 intact. The construction also permits an arc of length zero.

\subsection{What a mixed exchange can contribute}
On arc $j$, remove its fixed initial segment. Put $U=X_{j+1}$ and $V=X_{j-1}$.
The remainder starts with $U$ and any free label interleaved, then $V$.
It ends with $V$ and any free label interleaved, then $U$. Since pairs cannot
recross, $U$ moves only rightward across outsiders and $V$ only leftward.
Call an event involving two different groups or a free label \emph{mixed}.
The \emph{band} consists of gates 12, 13 and 14. Put $d=13-f_j$.

When $m=0$, the number of mixed events in the band is $3d$. Indeed the count of
$U$ in each active prefix of length $d-1,d,d+1$ drops from that length to zero.
Summing gives 42 mixed band events, 14 of them at gate 13. Similarly there are
eight mixed gate 11 events, leaving at most one internal gate 11 event.

When $m=1$, the nine required exits at gate 11 use the entire budget. Each initial
nonresident leaves exactly once and each entrant stays. The $U$ labels are absent
from the first 11 slots at the end and $V$ starts outside them. Every gate 11 event
is mixed, since an exit comes from $U$ or the free label and an entry comes from
$V$ or the free label. We bound the remaining mixed events on the next page.

\Guide{The normalization is proved in \name{Local}. The original arcs also satisfy the direction
constraints by \name{Chain.right} and \name{Chain.left}, without moving any events.}

\newpart
\section{An analytic bound for one group}

\lead{The free label.} Suppose $m=1$. Let $x$ be the initial number of $U$ labels
before the free label on one arc and $z$ the final number of $V$ labels before it.
The former count never increases and the latter never decreases. Since the free label
is a nonresident, $x+z\ge d-2$. Write $u_+=\max(u,0)$. Each of $U,V$ has at
least $d$ members, as their total is $d+11$. In the active prefix of length
$r=d-1,d,d+1$, the $U$ count drops from $r-[x<r]$ to zero. Thus the number
of mixed band events involving $U$ is $3d-\min(3,\pos{d+1-x})$.

Every other mixed band event moves the free label right past a $V$ label.
Before the first such event at least $\pos{d-2-x}$ members of $V$ precede it.
After the last at most $\min(z,d+1)$ do. The difference is nonnegative even if there
are no such events. Adding these two bounds gives, on this arc, at most
\[
                  2d-1+\min(x,d+1)+\min(z,d+1)                           \tag{3}
\]
mixed band events. The constant terms sum to 27. The two minima are charged
to the corresponding groups on their outward sides.

\subsection{Two sides of a group}
Read the two arcs on which a group of size $k$ is active in the directions
in which it moves rightward across outsiders. For $X_j$ the first side is arc $j-1$ read forward,
the second is arc $j+1$ read backward. Their fixed initial segments have lengths
$a=f_{j-1}$ and $b=f_{j+1}$. These two sides have opposite initial group orders by the
reversed boundary. Their final group orders coincide since the group is fixed
on the third arc. Let $e,f$ count the group's internal gate 11 events respectively.
Define
\[
 \begin{gathered}
 T=\max(3+e,14-m-b),\qquad S=\max(3+f,14-m-a),\\
 C=\binom{k}{2}-\binom{(k-T)_+}{2}-\binom{(k-S)_+}{2}.
 \end{gathered}\tag{4}
\]
We claim that the group's internal band count, plus its two charges in (3)
if $m=1$, is at most $C+mk$.

\lead{Proof.} Assign each pair to its side of exchange, written $(u,v)$ in that
side's initial order. Denote the first and second sets of ordered pairs by $M,N$.
For a set $D$ let $r_D(u)$ and $c_D(v)$ count occurrences as first and second entry.
If $j(v)$ is the number of group members before $v$ initially on the first side,
then $c_M(v)+r_N(v)=j(v)$. Write $F\subseteq M$ for the first side's band events.

For a fixed $u$, just before its last event in $F$ all its earlier partners are
to its left. At most two are in slots 12 and 13. Every partner now in the first 11
must have returned past gate 11 with a member of its own group, since the group
moves rightward across outsiders. Counting the last partner gives $r_F(u)\le3+e$.

At the first event in $F$ with second entry $v$, all its partners in this column
and the $r_N(v)$ earlier labels assigned to the opposite side are still ahead of $v$.
At most $14-a$ group members precede it. If a free label also precedes it, the bound
drops by one. Hence
\[
                  c_F(v)+\min(S,r_N(v))\ \le\ S+\epsilon_v,             \tag{5}
\]
where $\epsilon_v=0$ unless $m=1$ and $14-a\le j(v)<x$ on this side.
Indeed an excess requires $j(v)\ge14-a$ and $v$ still ahead of the free label,
so $v$ started ahead of it. The excess is at most one. Take $\epsilon_v=1$
in that exceptional range. A column with no event satisfies (5) immediately.

\Guide{The per-arc bound is \name{Free.mixed}. See \name{Partners}, \name{Assignment} and \name{Ordinal}
for the two directional bounds.}

\newpart
\section{The two surviving triples of lengths}

\lead{Completing the one-group bound.} Reserve the pairs of $M\setminus F$ in columns
with $j(v)>S$, and call the resulting set $D$. At most $(k-S-1)_+$ columns qualify.
Thus $r_F(u)+r_D(u)\le3+e+(k-S-1)_+\le T$, using $k+a+b=25-m$ and
$e\le1-m$. These pairs also belong to $M$, so
\[
 |F|+|D|+\sum_u\pos{r_M(u)-T}\le |M|.
\]
In the high columns, (5) and the identity for $j(v)$ give
$\pos{j(v)-S}\le c_D(v)+\pos{r_N(v)-S}+\epsilon_v$. In the other columns
the left side vanishes. The $j(v)$ range from zero to $k-1$. Summing and
eliminating $|D|$ gives
\[
 |F|+\sum_u\pos{r_M(u)-T}+\binom{(k-S)_+}{2}
 \le |M|+\sum_v\pos{r_N(v)-S}+\sum_v\epsilon_v .
\]
Add the opposite-side inequality with $S,T$ and $M,N$ interchanged.
The row excesses cancel. For $m=0$ the result is $C$. For $m=1$ the first
side's total exception is at most $\pos{x-(14-a)}$. Adding its charge
$\min(x,14-a)$ costs at most $x$. The corresponding count on the opposite
side is $k-x$ by the reversed boundary, giving $C+k$ as claimed. \hfill$\square$

\subsection{The remaining arithmetic}
Sum (4) over the three cyclic choices of group, adding $mk$ each time.
For $m=1$ this sum must reach $119-27=92$. For $m=0$ it must reach
$119-42=77$. The following maxima follow by substitution. To reproduce them,
take sorted positive triples with sum $25-m$ and largest entry at most 11.
For $m=1$ set every $e,f$ to zero. For $m=0$ allow either all zero or a single
one among the six entries. Rotation and reversal permit sorting.

\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\multicolumn{7}{@{}l}{\textbf{One free label}\quad Required sum at least 92}\\
\midrule
Sizes & $(2,11,11)$ & $(3,10,11)$ & $(4,9,11)$ & $(4,10,10)$ & $(5,8,11)$ & $(5,9,10)$\\
Bound & 79 & 78 & 84 & 78 & 88 & 83\\
Sizes & $(6,7,11)$ & $(6,8,10)$ & $(6,9,9)$ & $(7,7,10)$ & $(7,8,9)$ & $(8,8,8)$\\
Bound & 90 & 86 & 87 & 87 & 89 & 90\\
\midrule
\multicolumn{7}{@{}l}{\textbf{No free label}\quad Required sum at least 77}\\
\midrule
Sizes & $(3,11,11)$ & $(4,10,11)$ & $(5,9,11)$ & $(5,10,10)$ & $(6,8,11)$ & \\
Bound & 64 & 70 & 74 & 70 & 76 & \\
Sizes & $(6,9,10)$ & $(7,7,11)$ & $(7,8,10)$ & $(7,9,9)$ & $(8,8,9)$ & \\
Bound & 74 & 76 & 76 & \textbf{77} & \textbf{78} & \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Projecting a group to its two sides}
Only $(7,9,9)$ and $(8,8,9)$ remain. Number the members of one group in their
initial order on the first side. Retain only their internal exchanges, following the
first side and then the second side in reverse. This gives an increasing-to-decreasing
word in which each step swaps adjacent labels in increasing order. Each pair
occurs exactly once. In either outward reading, a local exchange at gate $i$ with
$q$ active outsiders in front has physical gate $g=a+i+q$ or $b+i+q$.

\Guide{See \name{Rows.bound}, \name{Lengths.free}, \name{Lengths.full}, \name{final\_lengths} and \name{Finite.Model}.}

\newpart
\section{Columns, occupied cells and finite certificates}

In an outward reading, the number of active outsiders before any fixed local
slot is nondecreasing. Thus two exchanges in decreasing order of $q$ cannot
share a local slot. Their local gates differ by at least two and the adjacent
transpositions commute. Stable sorting by $q$ therefore preserves the local
labels, gate and recorded physical gate of each exchange. The resulting word
uses columns
\[
 0,\ldots,25-a-k\qquad\text{and then}\qquad25-b-k,\ldots,0
\]
on the first and second sides respectively. Columns may be empty, and any
number of increasing adjacent swaps may be taken in a column. We allow every
local gate $1\le i<k$, dropping the previous restrictions at small gates. This enlarges the family and preserves every actual projection.

\subsection{Which records can coexist?}
Consider arc $j$ and gate $g\in\{12,13,14\}$. Write $r=g-f_j$.
An internal $U$ event at local gate $i$ occupies cell $i$. An internal $V$
event at local gate $\ell$ occupies cell $r-\ell$. These two events cannot
occupy the same cell. In fact if $i+\ell=r$, the numbers of $U$ labels in
the active prefixes of lengths $r-1$ and $r+1$ are respectively $(i-1,i+1)$
at the $U$ event and $(i,i)$ at the $V$ event. Both counts are nonincreasing
in forward time. Neither order is possible.

For a group let $h$ count its internal gate 13 events and $R$ the number of its
columns with at least one such event, counting the two sides separately.
Use the score $W=2h-R$. At gate 13, column and local gate determine one another
on each side. Cells on arc $j$ range from zero to $13-f_j$ and the two groups
cannot share them. Consequently $\sum R\le\sum_j(14-f_j)=17$.
There are $61-14=47$ internal gate 13 events, so
\[
                    \sum W\ge77,\qquad \sum(W+R)=94.                   \tag{6}
\]

\subsection{Why the finite search covers all paths}
A state is a column, a permutation and a bit recording whether gate 13 has been
used in this column. Advancing a column resets the bit and costs nothing.
Within a column any increasing adjacent swap is a successor. A gate 13 swap scores
one if the bit was clear and two otherwise, then sets the bit. Other swaps score
zero and leave the bit unchanged. The order by column and then by lexicographic
permutation increases strictly, so this is an acyclic recurrence.

For each state $s$, a certificate supplies a nonnegative upper bound $P(s)$ on
the score still available. The checker proves $P(s)\ge w+P(s')$ for each legal
step of score $w$ and the corresponding inequality for advancing a column.
The table of retained prefixes uses an accumulated score $u$ and a mask of
occupied local gates, separately for each side and each band gate. On taking a
step, add the score and insert the new occupancy bit if applicable.

For threshold $t$, the checked invariant says that either $u+P(s)<t$ or the
prefix record occurs in the table. The first alternative persists by the
inequalities. For the second, every successor that can still reach $t$ must be
represented. The initial state is checked explicitly. This proves coverage even for
nonoptimal intermediate prefixes. Separate witness paths establish attainability
of each retained terminal record in the projection model. They need not arise from
a real point set.

For reproduction, encode each permutation by its lexicographic rank. Store the
potential for each of the two bit values as a byte array indexed by rank. For each
record store six sets of local gates, one per side and band gate. There are at most
eight local gates, so six bytes suffice. Repeating a gate in a column can increase
the score, but does not insert a second copy in a set.

\Guide{See \name{Profiles}, \name{Cells} and the \name{Finite} modules \name{Weight}, \name{Dense},
\name{Sparse}, \name{Realize} and \name{Occupancy}.}

\newpart
\section{The final exclusion}

The maximum scores in the three groups are $19,29,29$ for $(7,9,9)$
and $24,24,30$ for $(8,8,9)$. By (6) the first case requires three maxima.
The second allows a loss of at most one in total. The two sides can be interchanged
by reversing the word and complementing the labels. The formalization checks both
orientations and their correspondence. The nine oriented score bands reduce to the
following six, giving 436 distinct records within their respective bands.

\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrr@{\qquad\qquad}lrr@{}}
\toprule
$(k,a,b)$ & $W$ & Records & $(k,a,b)$ & $W$ & Records\\
\midrule
$(7,9,9)$ &19 &10 & $(8,8,9)$ &23 &222\\
$(9,7,9)$ &29 &8  & $(9,8,8)$ &30 &4\\
$(8,8,9)$ &24 &16 & $(9,8,8)$ &29 &176\\
\bottomrule
\end{tabular}
\end{center}

Form the Cartesian products in cyclic group order. The first side of $X_j$
meets the second side of $X_{j+1}$ on the arc with resident group $X_{j-1}$.
For each triple first test the equality in (6). Then check for a common cell on
each arc in gate order $13,12,14$. Count only the first failure per triple.
The loss vector is in the order of the three displayed group sizes.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Sizes & Loss & Triples & Equality & Gate 13 & Gate 12 & Gate 14\\
\midrule
$(7,9,9)$ & $(0,0,0)$ & 640 & 512 & 128 & 0 & 0\\
$(8,8,9)$ & $(0,0,0)$ & 1\,024 & 640 & 378 & 6 & 0\\
$(8,8,9)$ & $(0,0,1)$ & 45\,056 & 24\,704 & 20\,318 & 34 & 0\\
$(8,8,9)$ & $(0,1,0)$ & 14\,208 & 5\,792 & 8\,399 & 15 & 2\\
$(8,8,9)$ & $(1,0,0)$ & 14\,208 & 5\,792 & 8\,399 & 15 & 2\\
\midrule
\rowcolor{soft}\textbf{Total} &&\textbf{75\,136}&\textbf{37\,440}&\textbf{37\,622}&\textbf{70}&\textbf{4}\\
\bottomrule
\end{tabular}
\end{center}

\lead{Conclusion.} Every triple fails a necessary condition. Thus $H\ge64$
is impossible for a reduced reversal on 28 labels. The real-plane sweep gives the
upper bound, and the integer configuration in Section 1 attains it. Hence
$\boxed{h(28)=63}$. \hfill$\square$

\subsection{Formal verification and its scope}
The Lean theorem \name{H28.halving\_lines\_28} quantifies over finite sets of
real points and counts distinct affine zero sets with nonzero normal vector.
Its \name{IsGreatest} conclusion includes both attainment and the upper bound.
The two certificate checks share the sweep, deletion, group-size bounds and
single-group coverage lemmas. One uses the original arcs. The other uses the
normalized prefixes of Section 3 and a different product test. Lean proves the
required properties of the numerals in the binary tables. Run \name{./verify.sh}
to rebuild the proofs and replay them in an empty environment. Replay is a
separate run of the same Lean kernel implementation. The exposition and any
question of priority remain open to independent review.

\vspace{2pt}
\begingroup
\small
\renewcommand{\refname}{References}

\endgroup
\end{document}